\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.97in,headheight=15pt,headsep=18pt,footskip=32pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{10565C}
\title{A Counterexample to Motivic Lifting over a Totally Imaginary Field}
\author{Christopher D. Long}
\date{30 December 2026}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Christopher D. Long},
 pdftitle={A Counterexample to Motivic Lifting over a Totally Imaginary Field},
 pdfsubject={Central torus quotients of motivic Galois groups over number fields},
 pdfkeywords={motivic lifting, CM motives, Hodge theory, Serre group, Galois representations}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathcal G}\newcommand{\T}{\mathcal T}\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\SO}{\mathrm{SO}}\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\End}{\operatorname{End}}
\newcommand{\A}{\overline{\Q}}\newcommand{\ad}{\operatorname{Ad}}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{cor}[thm]{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A Counterexample to Motivic Lifting\\[3pt]over a Totally Imaginary Field\par}
\medskip
{\large Christopher D. Long\par}
\smallskip
{\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}\quad $\cdot$ \quad Preprint, 30 December 2026}
\end{center}

\begin{abstract}
We construct a counterexample to the imaginary-field clause of Patrikis's motivic lifting conjecture, where totally imaginary means having no real embeddings. Over a number field of degree eight, an algebraic projector on the tensor product of the first cohomologies of two CM elliptic curves gives a $\mathrm{PGL}_2$-valued motivic representation. It admits no $\mathrm{GL}_2$ lift after any finite extension of coefficients, but it lifts after adjoining $i$ to the ground field. For representations factoring through the potentially CM quotient, we give a determinant criterion for lifting through a central torus quotient. Universal lifting in this category holds exactly when the ground field contains a CM field or its maximal totally real subfield is $\mathbb Q$. We also give a criterion for geometric Galois lifts with uniform good reduction, a rational-coefficient counterexample and a separate example with full projective monodromy. Separately, descent of a Kummer surface gives a real obstruction to an exact primitive exterior square in rank five.
\end{abstract}

\section{Introduction}
Passing from $\GL_2$ to $\PGL_2$ discards scalar matrices but preserves one piece of information about the determinant. At each embedding, its first Hodge index is determined modulo two. Indeed, if a lift has first indices $a,b$, the trace-zero adjoint has indices $0,\pm(a-b)$, and
\[
                       a+b\equiv a-b\pmod 2.
\]
We arrange for this parity to vary with the ground embedding over a field where every motivic line has constant first index.

Let $\G_{F,E}$ be the Betti group of pure Andr\'e motives over a number field $F$ with coefficients in a number field $E$. For imaginary $F$, Patrikis \cite[Conjectures 1.1.10 and 4.3.1]{P} asks for lifts through central torus quotients after a finite extension of $E$, keeping $F$ fixed. We first work over a Galois field of degree $24$ and then give the same construction over an octic subfield.

\begin{thm}\label{main}
Let $F$ be the splitting field over $\Q$ of $X^4+6X^2+4X+12$ and let $E=\Q(i,\sqrt3)$. Then $F$ is totally imaginary. There exists a homomorphism
\[
                    \rho:\G_{F,E}\longrightarrow\PGL_{2,E}
\]
factoring through the potentially CM quotient, with no lift to $\GL_{2,E'}$ for any finite extension $E'/E$. It lifts over $F(i)$ with coefficients in $E$. Corollary~\ref{minimal} gives the same obstruction over an octic subfield, with these coefficients.
\end{thm}

Conrad \cite[Example 6.8]{C} and Patrikis \cite[Remark 4.1.32]{P} give related obstructions over real fields. Here the obstruction persists after all real places disappear. The field $F$ has no CM subfield, a property crucial to the argument.

Sections 2--3 give the construction. Sections 4--11 classify potentially CM inputs and prove minimality in this category. Sections 12--17 treat Galois lifting and applications. In particular Theorem~\ref{both} tests both assertions of Corollary 4.1.27 of \cite{P}, and Theorem~\ref{uniform} gives a replacement criterion. Sections 18--19 examine two separate claims about K3 surfaces in \cite{Gu}.

\newpage
\section{Hodge indices of lines over the splitting field}
\lab{Two separate embeddings}
For a motivic line $D$ of weight $w$ with coefficients in any number field $B$, denote its first Hodge index by $p(\sigma,\iota)$ for embeddings $\sigma:F\to\C$ and $\iota:B\to\C$. We take $\Q(-1)$ to have first index one. The motivic weight decomposition and rank one give a single weight independent of both labels. We have
\begin{align}
p(h\sigma,h\iota)&=p(\sigma,\iota) \qquad(h\in\Gal(\A/\Q)), \label{diag}\\
p(\bar\sigma,\iota)&=w-p(\sigma,\iota). \label{swap}
\end{align}
For \eqref{diag} use the filtered de Rham realization over $F\otimes_\Q B$, whose graded ranks are constant on each field factor. For \eqref{swap} use the map on Betti cohomology induced by conjugating the complex variety. Its complex-linear extension interchanges the Hodge indices and preserves the coefficient label. This is the geometric conjugation in \cite[\S2, equation (1)]{G}.

Fix $\A\subset\C$ and let $c$ be ordinary complex conjugation. Applying \eqref{swap} to $(h\sigma,h\iota)$ and using \eqref{diag} on both sides gives
\[
     p(h^{-1}ch\sigma,\iota)=w-p(\sigma,\iota) .                  \tag{3}
\]
This identity holds for every $h$, even when the coefficient field contains the normal closure of the ground field.

\begin{lem}\label{line}
For the field $F$ in Theorem~\ref{main}, every such line satisfies $p(\sigma,\iota)=w/2$ at every label. The same holds over any number field containing no CM subfield.
\end{lem}
\begin{proof}
The quartic is strictly positive on the real line by completing the square in $6X^2+4X+12$. Its discriminant is $172800=3\cdot240^2$. Its reduction modulo $7$ is irreducible (no linear or monic quadratic divisor), and modulo $11$ it is
\[
       (X+2)(X^3-2X^2-X-5)
\]
with irreducible cubic. Thus the group contains a four-cycle and a three-cycle. Its order is divisible by twelve, and the only index-two subgroup of $S_4$ has no four-cycle. Hence the group is $S_4$. Its sign field is $L=\Q(\sqrt3)$.

Conjugation has no fixed root, so its conjugates on $F$ are the three double transpositions. For distinct ones $a,b$ the product $ab$ is the third. Applying (3) twice to $a,b$ and once to $ab$ gives $p=w-p$. Also $F$ contains no CM field, since on any such subfield all three would act by the same nonidentity involution, contradicting the product relation.

In general let $N$ be a finite Galois closure of the ground field $K$. Let $J$ be the subgroup of $\Gal(N/\Q)$ generated by products of two conjugations. It is normal. In the quotient all conjugations coincide and their common image is central. Thus $N^J$ is totally real or CM. Every subfield of $N^J$ is stable under conjugation and is totally real or CM by the same centrality. The function $p(-,\iota)$ is invariant under $J$ by (3). Its orbits on the embeddings of $K$ are the fibers of restriction to $K\cap N^J$, by Galois correspondence. If $K$ contains no CM field this intersection is totally real. Thus $p(\bar\sigma,\iota)=p(\sigma,\iota)$, proving the claim.
\end{proof}

\newpage
\section{The projector and the determinant obstruction}
\lab{The two CM actions}
Over $\Q$ take $A:y^2=x^3-x$ and $B:y^2=x^3+1$. Over $L(i)$ the automorphisms $u(x,y)=(-x,iy)$ and $v(x,y)=(\zeta x,y)$ act on the respective curves, with $\zeta=(-1+i\sqrt3)/2$. Write
\[
   V=h^1(A)\otimes h^1(B)(1),\quad
   I=u^*,\quad J_B=1+2v^*,\quad R=I\otimes J_B .
\]
On $h^1$ the relations are $I^2=-1$ and $(v^*)^2+v^*+1=0$, so $J_B^2=-3$. The involution of $L(i)/L$ negates both $I$ and $J_B$. Hence $R$ descends over $L$ by taking the average of the conjugate correspondences, equivalently half the pushforward. It satisfies $R^2=3$.

\lab{The orthogonal summand}
Distinguish the positive square root $s=\sqrt3$ in the ground field from a square root $t$ of $3$ in the coefficient field. Start with coefficients $\Q(t)$. The tensor of the alternating cup products, with the Tate twist, is a nondegenerate symmetric pairing on $V$ with values in the unit. Each of $I,J_B$ is skew-adjoint, since the adjoint of either curve automorphism is its inverse. Thus $R$ is self-adjoint. The image
\[
          M=\operatorname{im}\left(\frac{1-R/t}{2}:V\longrightarrow V\right)
\]
is an orthogonal summand. We use the ordinary Tannakian symmetry for motives.

Fix $\iota(t)=+\sqrt3$. At any embedding $\sigma$ of $L$ extended to $L(i)$, the eigenvalues on the two holomorphic differentials $dx/y$ are $\sigma(i)$ and $1+2\sigma(\zeta)=\sigma(i)\sigma(s)$. On the antiholomorphic lines the signs reverse. Thus $R$ acts by $-\sigma(s)$ on the two equal-type products and $+\sigma(s)$ on the two mixed products. The extension of $\sigma$ does not matter. The Tate twist gives
\[
\begin{array}{c|c|c}
 \sigma(s)&\text{first indices of } M&
 \text{first indices of } W=M\oplus\det M\\ \hline
 +\sqrt3&1,-1&1,0,-1\\
 -\sqrt3&0,0&0,0,0 .
\end{array}
\]
In particular $M$ has rank two. The determinant pairing identifies $(\det M)^{\otimes 2}$ with the unit, giving $W$ a quadratic form and orientation.

\begin{proof}[Proof of Theorem~\ref{main}]
Base change to $F$ and take $E=\Q(t,i)$. On Betti spaces the two simultaneous eigenlines in $M$ are isotropic by skew-adjointness of $I\otimes1$ and pair perfectly. Thus $W$ contains a hyperbolic plane. Choose the isomorphism $\SO(W_{\rm Betti})\simeq\PGL_2$ given by the adjoint model on traceless matrices. The action on $W$ defines $\rho$. Its construction uses CM elliptic curves, so it factors through the potentially CM quotient.

A lift after any further coefficient extension $E'$ would give a rank-two motive $U$ with $\End^0(U)\simeq W_{E'}$, where the superscript denotes trace zero. Fix an embedding of $E'$ extending the chosen $\iota$. For first indices $a_\sigma,b_\sigma$ of $U$ the adjoint has first indices $0,\pm(a_\sigma-b_\sigma)$. Thus
\[
 p_{\det U}(\sigma,\iota)=a_\sigma+b_\sigma
 \equiv a_\sigma-b_\sigma\equiv
 \begin{cases}1&\sigma(s)>0,\\0&\sigma(s)<0\end{cases}\pmod2 .
\]
Both signs occur. Lemma~\ref{line} makes this impossible. No assumption on the origin of $U$ beyond motivicity was used.

Over $F(i)$ both CM actions are defined. Over $E$ their eigenspaces split $M$ into dual lines $D,D^\vee$ by the pairing, so $\det M$ is trivial. The adjoint of $D\oplus\mathbf1$ matches $W$ by a similarity. Indeed match the fixed axes first, then scale one isotropic vector to obtain the same multiplier on the hyperbolic plane. The resulting identification of special orthogonal groups differs from the original one by an automorphism of split $\PGL_2$. Every such automorphism is inner and every element of $\PGL_2(E)$ lifts to $\GL_2(E)$.
\end{proof}

\newpage
\section{Identifying the geometric kernel}\label{kernel}
Let $K\subset\A$ be any number field. Work over $\A$ in the coefficient variable, taking the filtered union over number fields of coefficients with idempotents split. Let $\T_K$ be the Betti group of the full tensor category generated by Artin motives and potentially CM abelian varieties as in \cite[\S4.1.6]{P}. All motivic groups below use a fixed Betti embedding. Write $\Gamma_K=\Gal(\A/K)$, also viewed as a proconstant group. The following exact sequence can be proved independently of the lifting results.
\[
  1\longrightarrow S\longrightarrow\T_K\longrightarrow\Gamma_K\longrightarrow1 .
\]
Here $S$ is the group of the CM category over $\A$ in the ground variable.

\lab{Restriction and descent}
The Artin subcategory gives the faithfully flat arrow on the right by \cite[Proposition 2.21]{DM}. Its composite with the geometric group is trivial. Conversely each CM abelian variety over $\A$ is defined over a finite Galois extension $K'/K$. The first cohomology of its Weil restriction, after base change, is the sum over embeddings of the conjugate first cohomologies. The Weil restriction is potentially CM. Thus every geometric generator is a summand of a restriction, which gives a closed immersion on the left by the closed immersion criterion of \cite[Proposition 2.21]{DM}. Over the algebraic closure the CM endomorphisms split the first cohomologies into lines after coefficient extension. Hence $S$ is diagonalizable in the inverse-limit sense.

For a $K$-object $V$, a vector fixed by $S$ is a motivated map $\mathbf1\to V_{\A}$, defined over some finite Galois $K'/K$ by finiteness of the data. It belongs to the image of $h^0(\operatorname{Spec}K')\to V$. Indeed over $K'$ send the basis vectors of the split Artin object to the corresponding conjugate maps. This invariant map descends by normalized trace. For trace, compose the structure maps of the auxiliary smooth projective schemes with $\operatorname{Spec}K^\prime\to\operatorname{Spec}K$ and push the cycles forward. This finite direct image is distinct from the Weil restriction used for abelian varieties above. After scalar extension the schemes become disjoint unions, Lefschetz operations act componentwise, and trace sums the conjugate classes. Thus the kernel of the Artin arrow fixes the vector.

\lab{Why invariants suffice}
In any finite-type quotient $Q$ of $\T_K$, let $D_0$ be the image of $S$. Choose a finite-dimensional right-translation subrepresentation $W\subset\mathcal O(Q)$ containing generators of the defining ideal $I$ of $D_0$, using local finiteness of the regular representation. The stabilizer of $W\cap I$ is $D_0$. Indeed it contains $D_0$, and evaluating the translates of the generators at the identity gives the reverse inclusion. Since $D_0$ is diagonalizable, choose a $D_0$-equivariant projection $W\to W\cap I$. As an element of $\End(W)$ it is fixed by $S$. The preceding paragraph shows that the kernel of the Artin arrow fixes it, hence preserves $W\cap I$. Its image is therefore contained in $D_0$. This proves exactness on passing over all $Q$. In particular the argument does not require a connectedness conjecture for the full motivic group.

\newpage
\section{The integral lattice and the component action}\label{coords}
Let $\Omega=\Gal(\Q^{\rm cm}/\Q)$ for the compositum of all CM fields. Every finite set in this compositum lies in a finite Galois CM field, since the conjugations agree on each CM field and hence on the compositum of their conjugates. Write $c$ for the central conjugation of $\Omega$. We claim that
\[
 X^*(S)=\{b:\Omega\to\Z\ \text{locally constant}\mid b(g)+b(cg)
                           \text{ is constant}\}.
\]

\lab{Injectivity}
For a geometric line take its first index at each ground embedding with the coefficient embedding fixed. Choose a finite field of definition. Formula (3) and the product-of-conjugations argument in Lemma~\ref{line} give factorization through $\Omega$ and the asserted pair sum. A zero function gives zero indices also at the other coefficient embeddings by \eqref{diag}. The weight is zero. Forgetting a finite field of coefficients gives a rational Hodge structure of type $(0,0)$, hence a sum of units motivically by Andr\'e's theorem on Hodge classes on abelian varieties \cite[Theorem 0.6.2]{A}, applied to tensor powers and summands. The coefficient action on this sum is ordinary linear algebra. Motivated classes over $\C$ between these geometric objects descend to $\A$ by spreading their finite auxiliary data over a smooth connected base and specializing to an algebraic point. The target cohomology is constant, cycle classes are flat and the Lefschetz operators and their inverses commute with transport.

\lab{Integral surjectivity}
At a finite Galois CM level $M$, each CM type is realized on an abelian variety over $\A$ by \cite[Proposition 3.12 and Corollary 7.10]{M}. In its $h^1$ take the identity eigenspace for $M$ acting by endomorphisms, after extending coefficients. At ground label $g$, the holomorphic eigencharacters are the translates by $g$ of the original type. Thus its first index is the indicator of membership of $g^{-1}$ in that type. Inversion permutes CM types. Subtract from any function its pair sum times one type indicator. Switching just one conjugate pair in a type generates the corresponding elementary antisymmetric function by subtraction. These generate the remaining lattice integrally. The lattice is torsion free, so $S$ is a connected protorus.

\lab{Which side acts}
For $\gamma\in\Gamma_K$, conjugating the equations of a geometric line sends its index function to $g\mapsto b(g\gamma)$, leaving coefficients fixed. On a finite Galois level take the finite direct image of the object and projector as in Section~\ref{kernel}. The idempotents of the Artin algebra on this object label its geometric summands by embeddings. A component representative $t_\gamma$ carries the identity summand to the $\gamma$-summand. The character on the transported line is $b\circ\ad(t_\gamma^{-1})$. Indeed on the split Artin algebra the component sends the idempotent indexed by $\sigma$ to that indexed by $\gamma\sigma$. An $S$-element $s$ acts on $t_\gamma v$ by transporting the action of $t_\gamma^{-1}s t_\gamma$ on $v$. Thus evaluation at $g\gamma$ is inverse conjugation of evaluation at $g$. These assertions only require representatives in finite-type quotients retaining the chosen object and Artin algebra. This is a left action on functions and a right action on evaluations. Indeed $b\mapsto (g\mapsto b(g\gamma))$ composed with the corresponding operator for $\delta$ gives the operator for $\gamma\delta$.

\newpage
\section{Determinant residues}
Let $f:\widetilde H\to H$ be a surjection of linear algebraic groups with central torus kernel $Z$, and let $\rho:\T_K\to H$. Put $D=\rho(S)$ and $\widetilde D=f^{-1}(D)$. Both are tori. Indeed $\widetilde D$ is connected by connectedness of kernel and quotient. Its unipotent radical maps trivially to $D$ and hence is trivial. Its semisimple derived group lies in the central torus. Put
\[
       P=X_*(D),\quad \widetilde P=X_*(\widetilde D),\quad L_Z=X_*(Z).
\]
The component action by conjugation on these lattices is finite and trivial on $L_Z$. Use any lifts of normalizing elements upstairs. Changing lifts or component representatives only introduces elements of the abelian $\widetilde D$. The normalizer acts through its finite group of components.

Write $J_K$ for the image of $\Gamma_K$ in $\Omega$ and put
$R_K=K\cap\Q^{\rm cm}$. Then $J_K$ is the full subgroup fixing $R_K$, by Galois correspondence, and the right-translation orbits $gJ_K$ are open. Since $c$ is central, $R_K$ is totally real if $c\in J_K$, and CM otherwise. The latter holds exactly when $K$ contains a CM field. In the former case $R_K$ is the maximal totally real subfield of $K$, since any totally real field becomes CM on adjoining $i$.

By Section~\ref{coords} the evaluations $e_g:b\mapsto b(g)$ are cocharacters of $S$. The map $\rho|_S$ gives a locally constant family $m_g=\rho_*e_g\in P$ with
\[
               m_g+m_{cg}=w,\qquad m_{g\gamma}=m_g\cdot\gamma ,
\]
where the right action is inverse conjugation by the component. Conversely any such family (for some constant $w$) gives an equivariant map to $D$ by pairing with every character of $D$.

\lab{An integral invariant}
In a faithful representation of $\widetilde H$ the $Z$-weight spaces are stable by centrality. Their central weights span $X^*(Z)$ rationally. Select $a=\dim Z$ independent weights and take the determinants of the corresponding spaces. They give
\[
 \nu:\widetilde H\longrightarrow\Gm^a,\qquad
 \eta=\nu_*|_{L_Z}:L_Z\hookrightarrow\Z^a,\qquad
 B=\Z^a/\eta L_Z .
\]
The cokernel $B$ is finite, since taking determinants multiplies each selected weight by a positive integer. For any lift $x_g\in\widetilde P$ of $m_g$, put
\[
                 r_g=[\nu_*x_g]\in B .                                      \tag{4}
\]
Such lifts exist by exactness for split tori. Two lifts differ in $L_Z$, so (4) is independent of the lift. It also depends only on the $H$-conjugacy class of $m_g$. Lift the conjugating element to $\widetilde H$ and conjugate the cocharacter upstairs. Its determinant values stay fixed, and two lifts of the same cocharacter differ by a cocharacter into the central kernel. Consequently $r_g$ is constant on $gJ_K$, and $r_g+r_{cg}$ is the residue of $w$.

\begin{thm}\label{criterion}
Allow a finite coefficient extension. If $K$ contains a CM field, every $\rho:\T_K\to H$ lifts through $f$. Otherwise a lift exists if and only if $r_g$ is independent of $g$. In either case the composite of $\rho$ with the quotient from the full motivic group lifts exactly when $\rho$ lifts on $\T_K$.
\end{thm}

\newpage
\section{Extending a prescribed map on the kernel}\label{graph}
We isolate the descent argument for both applications. All target groups are linear algebraic groups. Let $p:B_1\to B_0$ be a surjection with torus kernel $A_0$, and $u:\T_K\to B_0$. Suppose $b:S\to B_1$ lifts $u|_S$ and satisfies
\[
       b(qs q^{-1})=h b(s) h^{-1}\qquad (p(h)=u(q)).
\]
This is required for every choice of $h$. The equality means equality of morphisms on the pullback and can be checked in finite-type images. In particular $b(S)$ centralizes $A_0$.

\lab{Passage to a finite component group}
Choose a finite-type quotient $Q$ retaining $u$ and the map $b$ on $S$. Indeed $\mathcal O(\T_K)\to\mathcal O(S)$ is surjective. Lift the finitely many functions needed for $b$ and include them and the coefficients of $u$ in a finitely generated Hopf subalgebra. Such subalgebras exhaust the coordinate ring, by taking matrix coefficients of finitely many representations and their duals. The image of $S$ is connected and has proconstant quotient of finite type, hence is $Q^\circ$. The chosen functions show that $b$ factors through $Q^\circ$, since their restrictions generate the image of $b^*$ and $\mathcal O(Q^\circ)\hookrightarrow\mathcal O(S)$. The equivariance identity descends by faithful flatness. Set
\[
 P_1=Q\times_{B_0} B_1,\qquad
 C_1=P_1/\{(s,b(s)):s\in Q^\circ\},\qquad \Delta=Q/Q^\circ .
\]
The graph is normal by the displayed identity. We have
\[
  1\to A_0\to C_1\to\Delta\to1,\qquad
       P_1\simeq Q\times_\Delta C_1 .
\]
Indeed the graph intersects $A_0$ trivially, and a point above $Q^\circ$ can be moved into $A_0$ by the graph. The natural comparison induces the identity on kernel and quotient. The action on $A_0$ factors through $\Delta$.

\lab{Inflation and return to algebraic groups}
Use discrete coefficients $A_0(\A)$ with this component action. Choose a normalized set section over the finite group $\Delta$. Its factor set gives a class in $H^2(\Delta,A_0(\A))$. If inflation to $\Gamma_K$ vanishes, a continuous cochain corrects the section to a homomorphism $\Gamma_K\to C_1(\A)$ over $\Delta$. Compactness and discreteness make it factor through a finite quotient refining $\Delta$. The resulting map from that finite constant group is algebraic. Combine it with $\T_K\to Q$ in the fiber product and project to $B_1$. On $S$ the component map to $C_1$ is the identity element, so this recovers precisely $b$. All maps descend after finite enlargement of coefficients, since only finitely many functions, points and equations occur. Splitting over $\Delta$ itself is unnecessary.

In degrees at least two, torsion in $A_0(\A)$ computes the same cohomology. The quotient is a discrete rational vector space with finite action. Its continuous cochains factor through finite quotients, where averaging gives acyclicity in positive degrees.
\newpage
\section{Proof of the determinant criterion}
\begin{proof}[Necessity in Theorem~\ref{criterion} for a lift on the full group]
Suppose $c\in J_K$. Extend $g$ to an automorphism of $\A$ and restrict to $K$ to obtain a ground embedding. At this embedding the Hodge cocharacter downstairs is $H(\C)$-conjugate to $m_g$. Indeed, on the geometric CM category the grading is evaluation at $g$, and restricting the fiber functor to $K$-motives gives the grading in question. On finite tensor generators the identifying torsor of fiber functors has a complex point. Two identifications on $\operatorname{Rep}(H)$ differ by $H(\C)$. Hence the determinants of any motivic lift have indices representing (4). These indices are constant by Lemma~\ref{line}, applied separately to each of the $a$ motivic lines. In detail, conjugate the lifted Hodge cocharacter by a lift of the element conjugating its projection to $m_g$. It now lands in $f^{-1}(D)$ and its determinants are unchanged. Over $\C$ the lattice of the split torus $\widetilde D$ is unchanged.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{criterion}]
Choose $y_g\in\Z^a$ representing $r_g$, constant on each orbit and with $y_g+y_{cg}$ independent of $g$. If $c\in J_K$, take a single representative of the common class. Otherwise $c$ pairs distinct orbits. Choose any integral representative $v$ of the residue of $w$, choose $y$ on one orbit of each pair, and prescribe $v-y$ on the other.

There is a unique $\widetilde m_g$ above $m_g$ with $\nu_*\widetilde m_g=y_g$. In fact add $\eta^{-1}(y_g-\nu_*x_g)$ to $x_g$. Uniqueness gives local constancy, equivariance and constant pair sum, since $(f_*,\nu_*)$ is injective on $\widetilde P$. This is an equivariant lift $b:S\to\widetilde D$.

Apply Section~\ref{graph} to $f,\rho,b$. Its equivariance identity holds since the action on $\widetilde D$ is by conjugation through any lift, independent of that lift. The remaining class is in $H^2(\Gamma_K,(\Q/\Z)^a)$ with \emph{trivial} action by centrality, so it vanishes by Tate's theorem \cite[Theorem 2.1.1]{P}. This finishes the proof.
\end{proof}

\lab{Equivalence to the parity test}
Suppose $c\in J_K$. Choose $\gamma\in\Gamma_K$ inducing $c$ and lift $w$ to $\widetilde w$. Form
\[
       d_g=x_g+x_g\cdot\gamma-\widetilde w\in L_Z .
\]
Changing $x_g$ adds twice a central vector. The choice of $\gamma$ is immaterial since its action on $x_g$ is determined by the projection and the unchanged determinant. For two labels,
\[
           \eta(d_g-d_h)=2(\nu_*x_g-\nu_*x_h).
\]
Thus $d_g=d_h$ modulo $2L_Z$ exactly when $r_g=r_h$, by cancellation in $\Z^a$ and injectivity of $\eta$. Reducing $\eta$ modulo two first could lose information. For $\GL_2\to\PGL_2$ the determinant gives $\eta=2$, and the residue is the parity of the root index.

\lab{A check on the integral quotient}
For $\GL_2\to\PGL_2$ one can replace $\nu=\det$ by $\det^2$, a character obtained by taking the determinant of two copies of the standard representation on the scalar weight space. This makes $\eta$ multiplication by four. At root indices $0,1$ one then finds the classes $0,2$ modulo four. Their reductions modulo two agree, while their actual residues are distinct. This illustrates why injectivity of $\eta$ over $\Z$ is the relevant input.

\begin{cor}
For every finite extension $K/F$ in Theorem~\ref{main}, the restriction lifts after coefficient extension exactly when $K$ contains a CM field.
\end{cor}
\begin{proof}
Both signs of $\sqrt3$ still occur. Apply Lemma~\ref{line} and Theorem~\ref{criterion}.
\end{proof}

\newpage
\section{Universal lifting on the potentially CM quotient}
\begin{thm}\label{universal}
For a number field $K$, every homomorphism from $\T_K$ lifts across every central torus quotient after finite enlargement of coefficients if and only if $K$ contains a CM field or $R_K=\Q$. In every negative case $\GL_2\to\PGL_2$ suffices to witness failure.
\end{thm}
\begin{proof}
The positive cases follow from Theorem~\ref{criterion}, since $R_K=\Q$ gives a single orbit. Otherwise $R_K$ is totally real of degree greater than one. Choose an embedding $\tau_0$ of $R_K$. Define
\[
 b(g)=\begin{cases}
    g(i)/i&g|_{R_K}=\tau_0,\\
    0&\text{otherwise}.
 \end{cases}
\]
Its pair sum is zero, so it is a character of $S$ by Section~\ref{coords}. Since $\gamma\in\Gamma_K$ fixes $R_K$, we have $b(g\gamma)=\epsilon(\gamma)b(g)$ for the sign $\epsilon$ of $K(i)/K$. In particular this works even for nonnormal $R_K$. Consider the split diagonal normalizer
\[
 N=\Gm\rtimes\{\pm1\}\subset\PGL_2,\qquad
 z\longmapsto[\operatorname{diag}(z,1)] .
\]
The permutation matrix interchanging the coordinates acts by inversion. Apply Section~\ref{graph} to $N\to\{\pm1\}$, $u=\epsilon$ and $b$. The sign rule gives exactly the required conjugation identity.

\lab{The twisted obstruction}
The discrete torsion module is $M(\epsilon)$, where $M=\Q/\Z$ is constant. The action comes from conjugation in $N$, with no cyclotomic factor. The diagonal and difference maps give
\[
 0\to M\to\operatorname{Ind}_{\Gamma_{K(i)}}^{\Gamma_K} M
       \to M(\epsilon)\to0 .
\]
The degree-two cohomology of the middle term vanishes by Shapiro and Tate over $K(i)$. The connecting map therefore injects $H^2(\Gamma_K,M(\epsilon))$ into $H^3(\Gamma_K,M)$. Restriction in degree three to the real places is injective by \cite[I, Theorem 4.10(c)]{D}, taking all places and passing to the direct limit over finite constant coefficients. Continuous cochains commute with this limit by compactness. By naturality it suffices to split the inflated extension at each real place. This is vacuous for totally imaginary $K$.

\lab{Real local splitting}
For a real conjugation $d\in\Gamma_K$, the finite-type quotient $Q$ of Section~\ref{graph} contains a point $q$ in the component of $d$ with $q^2=1$. Indeed the $\ell$-adic realization and Betti comparison give a section on geometric $\ell$-adic points of the Artin projection \cite[\S4.1.6]{P}. Fix an embedding of the coefficients in $\overline{\Q}_\ell$. The section maps $d$ to an involution above $d$, whose projection to $Q$ gives such a point after scalar extension. The equations in this component thus have an $\A$-point. Pair $q$ with the transposition in $N$ since $\epsilon(d)=-1$. Their class in $C_1$ defines the requisite section over $\langle d\rangle$. In $\Gamma_K\times_\Delta C_1$ pair $d$ with this class. Its square is the identity. The torsion comparison of Section~\ref{graph} is natural under restriction, so this tests the torsion class too. This uses only the order-two relation, with no comparison of discrete and $\ell$-adic cochains.

Section~\ref{graph} now supplies a map to $N$. The torus acts on the adjoint representation with weights $0,\pm1$, so its indices $0,\pm b(g)$ force both determinant parities. Lemma~\ref{line} excludes even a full motivic lift.
\end{proof}

\newpage
\section{A second construction using a Hecke character}\label{second}
We prove the negative direction of Theorem~\ref{universal} again by base change from the totally real field $R=R_K$. This proof is independent of the graph argument and the twisted $H^2$ calculation. Assume $K$ contains no CM field and $[R:\Q]>1$. Set $M=R(i)$, let $j$ be its relative involution, and choose a real place $v_0$ of $R$.

\lab{Prescribing one pair}
Let $U$ be the norm-one torus of $M/R$. The group $U(R)$ meets $U(R_\infty)$ times the integral finite units in a finite group. Indeed such elements are units of $M$ with all absolute values one, hence roots of unity. Choose a compact open subgroup $V$ of those finite units so that $U(R)\cap (U(R_\infty)V)=1$. On the open subgroup
\[
                 U(R)\,U(R_\infty)\,V\subset U(\mathbb A_R)
\]
define a character trivial on $U(R)V$ and equal to the circle coordinate at $v_0$ on $U(R_\infty)$, choosing one of the two complex embeddings. This is well defined by the intersection condition. Extend to the whole abelian group by divisibility of the circle. The extension $\lambda$ is continuous since the subgroup is open.

The character $\chi(x)=\lambda(x/jx)$ of $\mathbb A_M^\times$ kills $M^\times$, satisfies $\chi^j=\chi^{-1}$, and has infinity type $z/\bar z$ at the selected pair and $1$ elsewhere. It is algebraic. Its finite idelic values lie in a number field. To see this, take an open compact subgroup of the finite units in its kernel, use finiteness of the ray class quotient, and raise representatives to its exponent. Their powers are then values of the algebraic infinity type on principal elements, in a fixed number field. Adjoining the finitely many representative values suffices.

\lab{The induced pairing}
By \cite[Chapter I, Theorem 4.1, Remark 4.2 and Theorem 5.1]{H} and \cite[Theorem 0.6.2 and its following discussion]{A}, this character gives a potentially CM motivic line $D$ over $M$. At the coefficient embedding defining $\chi$, its first indices are $1,-1$ at the selected pair up to interchange, and zero elsewhere. Conjugacy, duality and uniqueness give $D^j\simeq D^\vee$. Here $j$ acts on the ground field alone. The passage from absolute Hodge to motivated projectors on abelian motives follows over the algebraic closure from Andr\'e and over the field of definition by trace.

Take the finite direct image to $R$. It belongs to the potentially CM category by the restriction-of-scalars construction of Section~\ref{kernel}, applied to tensor products by selecting matching summands with the Artin idempotents. Over $M$ it is $D\oplus D^j$. Give this sum the symmetric form pairing the two lines by the displayed duality and zero on each line. At a real place of $R$, geometric Betti conjugation exchanges the two lines by inverse linear maps, since it fixes coefficient scalars and squares to one. In a basis $e,C(e)$ for this involution $C$ the matrix of the form has equal off-diagonal entries and zero diagonal. Thus conjugation fixes the form. Betti faithfulness and trace descend it to $R$.

Adjoin the determinant as in Section 3 and base change to $K$. Both parities occur, giving the asserted obstruction by Lemma~\ref{line}.
\newpage
\section{An octic counterexample and its minimality}\label{octic}
\begin{cor}\label{minimal}
Among totally imaginary number fields admitting a counterexample with input factoring through $\T_K$, the least degree over $\Q$ is eight. One example is $K=\Q(\beta)$, where
\[
 \beta^8+8\beta^5+78\beta^4+96\beta^3+160\beta^2-264\beta+1473=0 .
\]
For this $K$, the counterexample is obtained by base change of the two-curve projector of Section 3.
\end{cor}
\begin{proof}
Write $f$ for the quartic of Theorem~\ref{main}. Choose a root $\alpha$, put $s=\sqrt3$ and set $K=L(\alpha)$ with $L=\Q(s)$. In $S_4$ the stabilizer of $\alpha$ is $S_3$, meeting $A_4$ in an order-three subgroup $U$. Hence $K=F^U$ has degree eight. It has no real embedding, since $\alpha$ would have to map to a real root, and contains no CM field since $F$ contains none. In fact $R_K=L$: the three double transpositions generate the normal Klein four group $V_4$, and $\langle U,V_4\rangle=A_4$. Thus $K\cap F^{V_4}=L$.

Take $\beta=\alpha+s$. Write
\[
 f(X-s)=A(X)-sB(X),\quad A=X^4+24X^2+4X+39,\quad
 B=4(X^3+6X+1).
\]
Since $B(\beta)=0$ would force $[\Q(\beta):\Q]\le3$ and hence $[K:\Q]\le6$, one has $s=A(\beta)/B(\beta)$. Consequently $\Q(\beta)=K$ and $A^2-3B^2$ is the displayed irreducible polynomial.

\lab{Existence without the classification}
The tensor and projector of Section 3 are defined over $L$, so they give the required input directly over $K$. At a fixed positive coefficient label four ground embeddings have adjoint indices $1,0,-1$ and the other four have $0,0,0$. Any determinant line would have constant index by Lemma~\ref{line}. This also follows directly on the eight labels $S_4/U$. Each of the three double transpositions negates $2p-w$ and two multiply to the third. This contradiction requires no descent from a representation given only over $F$.

\lab{Lower bound without twisted cohomology}
By the positive direction of Theorem~\ref{criterion}, failure requires $K$ to contain no CM field and $[R_K:\Q]\ge2$, since $R_K=\Q$ gives a single orbit. For a totally imaginary $K$ the degree over the totally real $R_K$ is even by counting embeddings above one real place. Relative degree two would make $K$ CM. Thus $[K:R_K]\ge4$ and $[K:\Q]\ge8$.
\end{proof}
The lower bound concerns the stated class of inputs, including when all full motivic lifts are allowed. It makes no assertion about minimality for arbitrary motives.
\newpage
\section{Comparison with the lifting statements}\label{comparison}
\lab{Versions and scope}
We use the linked author version of \cite{P}. Its Conjecture 4.3.1 allows extension of coefficients for imaginary $F$. Proposition 4.1.30 explicitly says totally imaginary for the potentially CM quotient. With the usual meaning of no real embeddings, Theorem~\ref{main} contradicts these assertions. Theorem~\ref{universal} concerns only the potentially CM quotient. We leave open general motivic lifting over fields containing CM fields and the general question allowing finite ground extension.

\lab{The integral choice}
In \cite{P} the field $F_{\rm cm}$ may be totally real. The congruence part of \cite[Corollary 2.3.16]{P} uses representatives modulo conjugation and prescribes the partner by subtraction from a common weight. A singleton orbit requires equality integrally. On $L$ take the two classes $0,1$ modulo two and pull them to $F$. They factor through $F_{\rm cm}$ and both double to zero modulo two. No integral representatives on the real $F_{\rm cm}$ have constant doubles. Indeed the products of conjugations generate the Klein four group. Its degree-six fixed field is totally real, contains $L$, and equals $F_{\rm cm}$ by the definition in \cite[notation preceding Chapter 2]{P}.

\lab{An independent test on Galois representations}
Enlarge $E$ to contain $F$ as well. The system attached to $\rho$ satisfies \cite[Definition 1.1]{G}. Outside places over $2,3$ and the archimedean places, good reduction follows from that of the curves and smooth proper comparison, including crystallinity at places above the coefficient prime. The adjoint is faithful and the projector is algebraic. For each $\tau:F\hookrightarrow E$ the cocharacter class is that of $\operatorname{diag}(z^{e_\tau},1)$ modulo scalars, with $e_\tau=1$ for $\tau(s)=t$ and $0$ otherwise. Indeed comparison gives the indices in Section 3 for every coefficient embedding, with simultaneous transport of $t$ and $\tau(s)$. Inversion preserves the class and every conjugation fixes both square roots. Thus the central weight is zero and the required symmetry holds for every conjugation.

A geometric lift at even one prime would have a geometric determinant, locally algebraic at the places above that prime. Its labelled indices are parallel by the rank-one correspondence and Weil--Artin descent \cite[\S2.3, Lemma 2.3.4 and Theorem 2.3.13]{P}. Here is a direct check of parallelism. For a locally algebraic determinant with indices $n_\tau$, reciprocity on a finite-index subgroup of units gives $\prod_\tau\tau(u)^{n_\tau}=1$ up to a uniform sign convention on indices. Indeed away from the coefficient prime the local unit images are finite and almost all trivial, and at that prime one may restrict to the subgroup with algebraic formula. Transport this identity to $\C$ by every embedding of the field generated by the images of $F$ and take logarithms of absolute values. By Dirichlet's unit theorem the pair sums for each conjugation are constant, necessarily twice the mean. The three conjugations then force every index to be that mean, by the calculation in Lemma~\ref{line}.

The determinant would therefore have constant parity, contrary to the adjoint indices in Section 3. This excludes even a single geometric lift, regardless of the finite ramification set. Extending local coefficients leaves all the original ground embeddings and their inconsistent parities in place. Adjoining $i$ to the ground field instead changes the available determinant lines, as the lift of Section 3 illustrates. Under the same field convention, this conclusion conflicts with \cite[Theorem 1.3 and the first assertion of Corollary 1.6]{G}. The choice preceding Lemma 3.1 on p.~2407 (Lemma 3.4 in the preprint) overlooks the singleton constraint. For the complement $\mathrm{SL}_2$ the map $\xi$ is the determinant, so no choice of lifts gives the required Hecke character. The later assertion allowing ground extension is separate.

\newpage
\section{Two tests of the monodromy hypotheses}\label{tests}
Work over $\overline{\Q}_\ell$. A geometric representation is continuous, unramified almost everywhere and de Rham above $\ell$. We give $\Q_\ell(-1)$ index one. A simultaneous change of signs preserves the obstruction.

\begin{thm}\label{both}
At each prime the representation of Section~3 contradicts the geometric lifting conclusion of \cite[Theorems 1.1.8 and 3.2.10]{P} and \cite[Theorem 5.6]{S}. It also contradicts the first assertion of \cite[Corollary 4.1.27]{P}. Its underlying rational motive contradicts the second assertion of that corollary.
\end{thm}
\begin{proof}
Write $W=M\oplus\det M$. Its motivic group is a subgroup of $\SO(W)$ by the motivated form and orientation. This realizes the factorization required on pp.~111--112 of \cite{P}, using the faithful ternary representation of $H=\PGL_2$ and $\widetilde H=\GL_2$. The motivic group of $W_{\bar F}$ is connected. Indeed over $F(i)$ the summands are $D,D^{-1},1$, so over $\bar F$ the group is a subgroup of one multiplicative group. It cannot be finite, since $D$ has a nonzero index at some embedding. Equivalently this group is an image of the torus of Section~\ref{kernel}. Connectedness here is over the \emph{geometric ground field}.

For arithmetic monodromy in \cite[Hypothesis 3.2.4]{P}, restrict to $F(i)$. The same nonzero index forces the image of the character of $D$ to be infinite. Thus the monodromy is a connected torus. Its irreducibles are powers of the tautological character. Their labels factor through $\Q(i,\sqrt3)$ by the two eigenvalue calculations and are negated by conjugation, since the conjugate eigenspaces pair to the unit. This verifies both parts of the hypothesis for every irreducible. The last paragraph of that hypothesis permits precisely such a finite restriction. Section~\ref{comparison} excludes the asserted lift over $F$.

For the rational assertion return to $E=\Q(i,\sqrt3)$ and forget the $E$-action, retaining the underlying rational motive $N$ as in \cite[pp.~107--108]{P}. The endomorphisms by $E$ commute with the motivic action. Over $\overline{\Q}_\ell$ their primitive idempotents give
\[
 N_\ell\otimes_{\Q_\ell}\overline{\Q}_\ell
     =\bigoplus_{\iota:E\hookrightarrow\overline{\Q}_\ell} W_\iota,\qquad
 \G^N_{F,\overline{\Q}_\ell}\hookrightarrow
 \prod_\iota\SO(W_\iota)\hookrightarrow\GL(N_{\ell,\overline{\Q}_\ell}).
\]
Each form and orientation is a tensor on its idempotent summand, fixed by the group after scalar extension. The second arrow is the faithful block action and the composite is the defining representation. Take the product of the split adjoint quotient maps $\GL_2\to\SO(W_\iota)$. Its kernel is a central torus. Projection of a geometric lift onto the original factor contradicts Section~\ref{comparison}. The intermediate group in the corollary is allowed over $\overline{\Q}_\ell$.
\end{proof}

\lab{Where rationality ceases to help}
For $E=\Q(i,\sqrt3)$ the full multiset of indices of $N$ is constant. Two blocks have indices $-1,0,1$ and two have only zeroes. Which two are nontrivial depends on the label. This compares cocharacters up to conjugacy in the full general linear group. In the displayed intermediate group the two differently labelled blocks cannot be exchanged by conjugation. The proof of the second assertion needs precisely the stronger control in the intermediate group. The proof of \cite[Proposition 4.1.30]{P} invokes the first assertion of that same corollary. For a rational motive one can recover the conclusion if the labelled classes are constant in $H$ itself. Indeed their residues are then constant, so Theorem~\ref{uniform} below applies.

\newpage
\section{An example with full projective monodromy}\label{dense}
The torus example alone does not test \cite[Proposition 3.2.7]{P}. The following variant uses automorphic input only for a geometric representation, with no claim of a motivic realization.

\begin{thm}\label{denseex}
For $\ell$ in a set of rational primes of Dirichlet density one there is a geometric representation $\Gamma_F\to\PGL_2(\overline{\Q}_\ell)$ with Zariski-dense image satisfying \cite[Hypothesis 3.2.4]{P} and having no geometric lift to $\GL_2$. Thus \cite[Proposition 3.2.7]{P} fails even for the dual of $\mathrm{SL}_2\subset\GL_2$.
\end{thm}
\begin{proof}
First construct a non-dihedral cusp form $\pi$ on $\GL_2(\mathbb A_L)$ with discrete series of lowest weights $2,3$ at the two real places of $L=\Q(\sqrt3)$. Take the quaternion algebra ramified at the two real places and two finite places. At infinity take the trivial representation at the first place and the standard representation of the norm-one quaternions at the second, with positive scalars acting trivially. Its central character is the sign at the second place. Extend this to an idele class character of finite order. Chevalley's congruence theorem for units \cite{Ch} provides a modulus for which the units congruent to one have positive second sign. Choose the two finite places outside this modulus. Extend the inverse sign on the image of units to the finite residue group, then extend over the finite ideal class group using divisibility of the roots of unity.

At the two finite division places use unramified characters through reduced norm, taking square roots of the unramified central values. These types occur at sufficiently small level elsewhere. Indeed prescribe the indicated types at infinity and the two places, the central character everywhere, and a compact open level elsewhere small enough on the center. Rational projective quaternion units are discrete in the adelic projective group. Their intersection with the indicated compact set modulo center is finite. Shrinking at a split place removes every nonidentity element since a rational element scalar there is central. A matrix coefficient of the prescribed types on the identity double coset therefore extends by zero, consistently on overlaps. Use compactness modulo center to extract a constituent. The nontrivial norm-one type excludes characters. Jacquet--Langlands \cite{JL,DL} gives $\pi$ with Steinberg twists at the two places. Quadratic automorphic induction cannot have such local monodromy.

The adjoint transfer $\operatorname{Sym}^2\pi\otimes\omega_\pi^{-1}$ is cuspidal by Gelbart--Jacquet \cite{GJ}, self-dual with trivial determinant. At a weight $k$ place the exponents are $1-k,0,k-1$, so it is regular algebraic on $\GL_3$ and polarized with trivial polarizing character. Three distinct entries are extremely regular since equal-size proper subset sums distinguish subsets. Apply \cite[Theorems 2.1.1 and 5.5.2]{B}, whose CM convention includes totally real fields. Center the weights by a Tate twist. The representation is irreducible for the asserted primes, self-dual and orthogonal in odd dimension, with trivial determinant by unramified compatibility and density. Its image in $\SO_3$ is infinite by its weights. A proper positive-dimensional connected reductive subgroup is a torus, whose normalizer preserves a line. The closure is reductive by irreducibility, hence is all of $\SO_3$.

Restriction to $F$ preserves density. The projective gaps are $1,2$ according to the restriction to $L$. All irreducibles of $\PGL_2$ have symmetric weights, verifying the hypothesis since $L\subset F_{\rm cm}$. A determinant would have both parities, which is impossible.
\end{proof}

\newpage
\section{A replacement for geometric lifting}\label{repair}
Let $K$ be any number field. For a central torus quotient $f:\widetilde H\to H$ use $Z,\nu,\eta,B$ of Section~6 over algebraically closed coefficients. For any cocharacter class $[\mu]$ of $H$ let $r(\mu)=[\nu_*\widetilde\mu]\in B$. The inverse image under $f$ of the image torus is a torus, so the argument of (4) still applies. The map $(f,\nu)$ onto $H\times\Gm^a$ is a central isogeny with finite kernel $A\subset Z$. In particular a class above $[\mu]$ is determined uniquely by its $\nu$-coordinate and exists exactly for coordinates in the indicated residue class.

Call an integral family $b_\tau\in\Z^a$, indexed by embeddings of $K$, admissible if $b_\tau+b_{d\tau}$ is constant for all labels and all complex conjugations $d$, transporting labels to algebraic numbers. Equivalently it factors through $R_K$ and has constant conjugate sums, by Lemma~\ref{line}'s orbit argument. For real $R_K$ this means constant. These are exactly the labelled types of geometric characters with values in $\Gm^a$. Necessity follows from units as in Section~\ref{comparison}. For sufficiency, the monomial on units for each coordinate has absolute value one at every conjugate, hence is torsion by Kronecker. Trivialize it on a congruence subgroup by \cite{Ch}. This defines the prescribed principal-ideal character on a ray subgroup, and extending over the finite ray class quotient gives an algebraic Hecke character, with the reciprocity sign chosen for the stated indices. Its realizations have good reduction away from a fixed finite set.

\begin{thm}\label{uniform}
A geometric $\rho:\Gamma_K\to H(\overline{\Q}_\ell)$ with labelled classes $[\mu_\tau]$ lifts geometrically if and only if there is an admissible family $b_\tau$ representing $r(\mu_\tau)$. Any such family can be prescribed as the types of $\nu$ of the lift. For groups, labels and $b$ fixed over algebraic numbers, and inputs of good reduction outside fixed $S$ as in \cite[Definition 1.1(1)]{G}, the lifts have good reduction outside a common finite $P\supset S$, uniformly in the prime and the input. Their $\nu$-coordinates agree with the realizations of one Hecke character after a common finite ground extension.
\end{thm}
Necessity follows by composition with $\nu$. We give a proof of sufficiency, retaining the uniformity in \cite{G}. In the single-prime case choose algebraic models when available. The proof there needs only the abstract finite kernel and the type of a split torus. We use the obstruction and inertia correction strategy of \cite[\S3]{G}. The change is to impose integral admissibility before constructing the auxiliary Hecke character.

\lab{The local input}
A de Rham (respectively crystalline) representation through $H$ has a local lift of the same kind through $f$, with any prescribed lift of its labelled classes. We recall the argument of \cite[Corollaries 3.2.12--13]{P} to separate it from the global assertion. First take a continuous lift by \cite[Proposition 6.4]{C}. Its labelled Sen operators map under $df$ to the differentials of the Hodge--Tate cocharacters up to conjugacy. This uses functoriality of Sen operators under tensor operations and subquotients \cite[\S2.2]{P}. Lift the conjugations. The differences from the prescribed differentials lie in $\operatorname{Lie}Z$. To realize the differences by local characters we first arrange that they have rational lattice coordinates. An arbitrary continuous lift need not have this property.

\newpage
\lab{Controlling the initial lift}
On the local Galois group modify the continuous lift by a $Z$-character to make its $\nu$-coordinate finite. In Smith coordinates it suffices to extract a root of a continuous character up to finite order. The image lies in the units of a finite coefficient field. Modulo torsion this unit group is a finite free $\Z_\ell$-module. Choose generators, lift them to principal units and take the required roots in a finite extension, choosing principal-unit roots. Continuous $\Z_\ell$-powers give the desired character up to torsion. The modified $\nu$-Sen operators vanish. Applying $d\nu$ to the differences thus gives integral coordinates. Applying $\eta^{-1}$ over $\Q$ gives the required rationality. Arbitrary rational labelled corrections are realized by local reciprocity on units and the same root argument, extending trivially on a uniformizer. The corrected Sen operators are semisimple with integral eigenvalues in a faithful representation, hence give a Hodge--Tate lift by Sen's criterion. Now \cite[Proposition 6.5]{C} yields a lift of the required kind. If its cocharacters differ from the prescribed ones, the differences are integral central cocharacters. Correct them with crystalline characters of the local field, using products of labelled Lubin--Tate characters. This last adjustment needs no global descent. In particular this proof has no dependence on the sufficiency of a global congruence criterion.

\lab{A uniform cohomology observation}
Write $\Gamma_U$ for the Galois group over $K$ unramified outside $U$, which contains the archimedean places and those dividing $|A|$. Identify the finite constant group $A$ with a subgroup of $Z_{\rm tors}\simeq(\Q/\Z)^a$. For any additional finite set $V$ disjoint from $U$, a class in $H^2(\Gamma_{U\cup V},A)$ trivial at $V$ comes from $H^2(\Gamma_U,A)$.

Indeed the Poitou--Tate sequence \cite[I, Theorem 4.10]{D} identifies the obstruction to realizing the tuple at $U$ with its pairing against $H^0(K,A^*)$, where $A^*=\operatorname{Hom}(A,\Gm)$. It vanishes by the sequence for $U\cup V$. Subtract an inflated realization. The remaining locally trivial class lies in $\Sha^2_{U\cup V}(A)$, where $\Sha$ denotes the kernel of localization at the indicated places. The map from $\Sha^2_U(A)$ is surjective. Its dual under Poitou--Tate is the inclusion
\[
      \Sha^1_{U\cup V}(A^*)\hookrightarrow\Sha^1_U(A^*).
\]
In fact a cocycle trivial locally at $V$ vanishes on inertia there since inertia acts trivially on $A^*$. It descends through the normal closure of those inertia groups. The duality used here is natural for enlargement of the allowed places, pairing inflation on degree two with descent on locally trivial degree one (equivalently extension of the local trivializations by zero on the unramified degree-two side). At real places use modified local cohomology.

The fixed group $H^2(\Gamma_U,A)$ is finite. Tate's vanishing $H^2(\Gamma_K,\Q/\Z)=0$ for trivial action \cite[Theorem 2.1.1]{P} kills its image in $Z_{\rm tors}$. Continuous trivializing cochains have finite image and factor through finite quotients by compactness. Consequently there are one integer $m$ divisible by the exponent of $A$ and one fixed finite enlargement $U'$ of $U$ such that all the classes above vanish in $H^2(\Gamma_{U'\cup V},Z[m])$. No bound on the norms of the primes in $V$ enters.

\newpage
\lab{Proof of Theorem~\ref{uniform}}
Choose the Hecke character $\psi$ of type $b$ and write $\psi_\ell$ for its realization with the chosen coefficient embedding. Include its bad places and $S$ in $U$. Put $V=\{v\mid\ell\}\setminus U$. The pair $(\rho,\psi_\ell)$ gives an obstruction to lifting through $(f,\nu)$ in $H^2(\Gamma_{U\cup V},A)$. Continuous set lifts exist by local analytic sections of the isogeny and clopen refinement on the compact source, enlarging coefficients if necessary. At $v\in V$ choose a crystalline lift with the prescribed classes. Its $\nu$-coordinate divided by $\psi_\ell$ is crystalline of weight zero, hence unramified. An unramified $Z$-twist kills the ratio by lifting its unit Frobenius value through the isogeny of tori. Thus the obstruction is locally zero at $V$.

The preceding observation gives a lift of $\rho$ on $\Gamma_{U'\cup V}$, with $\nu$-coordinate $\psi_\ell$ times a character in $\nu(Z[m])$. Indeed multiply the set lift by the inverse of a cochain with the given coboundary. At each place above $\ell$ compare with a prescribed local de Rham lift. The quotient is a $Z$-character whose image under $\nu$ has finite inertia, since de Rham characters of weight zero are potentially unramified. The isogeny gives finite inertia for the quotient itself. It is de Rham of weight zero.

At $v\in V$ comparison with the exact crystalline lift shows that the ratio takes values in $Z[m]$, since $\ker(\nu|_Z)=A\subset Z[m]$. Correct its inverse on inertia as follows. Choose a fixed modulus $\mathfrak n$ whose congruence units are $m$th powers of units by \cite[Theorem 1]{Ch}. Omit primes dividing $\mathfrak n$ or in $U'$ from the correction and include them in $P$. On the product of unit groups at the remaining places of $V$ prescribe the inverse ratios by reciprocity. On global units their product factors through reduction modulo $\mathfrak n$. Compensate by its inverse on the image of units there, extending to the finite residue group. The resulting character of the finite idelic units is trivial on global units. Extend it over the idele classes, trivially at infinity. These two extensions can be taken of bounded order since the first index is bounded by the size of the fixed residue group and the second by the class number. The resulting global twist restores crystallinity outside $P$ and introduces no other bad primes there.

The remaining finite ratio to $\psi_\ell$ in the $\nu$-coordinate has bounded order, is unramified outside $P$ (a finite crystalline character is unramified), and hence is killed by a common finite extension by Hermite--Minkowski. This proves the theorem. \hfill$\square$

\lab{Symmetry}
For the symmetry of \cite[Definition 1.1(2)]{G}, residues factor through $R_K$ and have constant conjugate sums in $B$ by (4). If $R_K$ is CM, lift one residue per pair and prescribe the partner by subtraction from any lift of the common sum. Otherwise constancy of the residues is necessary and sufficient. The lifted classes again have the required symmetry. Indeed lift the central weight with the prescribed sum as $\nu$-coordinate. Uniqueness over a fixed cocharacter makes it central by conjugation. The same uniqueness gives the pair identity up to conjugacy. One may extend coefficient fields to define all the data.

\newpage
\section{Which conclusions require a change of field?}
\lab{The fixed-field assertions}
Theorem~\ref{uniform} gives an individual test even without Hodge symmetry. In the symmetric case it supplies the extra hypothesis for \cite[Theorem 1.3 and Corollary 1.6, first assertion]{G}. The same obstruction affects \cite[Corollaries 3.12 and 3.14]{G}. In both, the lift is required over the original field before restricting an abelian coordinate. Take the example of Section~3. For Corollary 3.14 read the hypothesis with the abelianization of the input, as in its proof. Here $H^{\rm ab}=1$, so even the required coefficient bound is automatic. The displayed tilde on the input in that hypothesis would otherwise refer to a lift not yet given.

Corollary 3.12 with admissible coordinates follows directly from Theorem~\ref{uniform} with $\nu=\xi$ of \cite{G}. For Corollary 3.14 fix the faithful test representation of $H^{\rm ab}$ in advance, or bound its dimension. In addition to the preceding correction this makes the uniformity explicit. Each of its weight characters evaluated on the abelian input has Frobenius values of bounded degree at the specified density-one set. Divide by a fixed Hecke character of matching type. The ratio has finite order by class field theory (weight zero and finite inertia everywhere), and its Frobenius values are roots of unity of bounded degree. Chebotarev therefore bounds its order. For a fixed test representation repeat for all weights. For varying bounded dimension, use a fixed basis of characters of the torus part instead: the splitting field of each characteristic polynomial has uniformly bounded degree, and the weights of a faithful representation generate the character group, so the same degree bound applies to every fixed character.

Apply this argument to a finite generating set of $X^*(H^{\rm ab})$, including torsion. The labelled types are fixed and admissible by rank one. The finite ratios disappear over a common extension by good reduction and Hermite--Minkowski. The map from $\widetilde H^{\rm ab}$ to $H^{\rm ab}\times\Gm^a$ has finite kernel since commutators lift and $\nu|_Z$ is an isogeny. Choose a Hecke character in the identity torus of $\widetilde H^{\rm ab}$ matching the lifted types. They are admissible coordinatewise by the symmetry proved above. Its image differs from the two fixed characters by fixed finite characters. Kill these and the remaining bounded finite kernel by the same argument. This gives the claimed potential compatibility of abelianizations. With only finitely many exceptional members of a system, absorb their finite ratios separately. Without fixing or bounding the test, a uniform version already fails for $H=\Gm$ with a split projection. Take characters of growing $p$-power order in the cyclotomic tower over $\Q$, with fixed bad prime $p$ and zero weights. The direct sum of all powers up to order minus one is faithful and gives rational characteristic polynomials, yet no common finite extension trivializes the characters.

\lab{Finite central kernels}
For a central isogeny $J\to H$ with finite kernel $C$, embed $C$ in a torus $T$ and push out to $J\times^C T$. Use the map to $T/C$ as $\nu$. If each local cocharacter lifts to $J$, take $b=0$ and $\psi=1$. The proof of Theorem~\ref{uniform} is uniform even for varying such cocharacters, since only the zero auxiliary type is used. Over the common field killing the finite ratio, the lift lands in $J$.

\newpage
\lab{Multiplicative type}
For a general central kernel of multiplicative type first lift to the quotient of the source by the connected kernel, using the preceding finite case. Include $i$ in the new ground field. When the original classes satisfy Hodge symmetry and lift to the source, the intermediate classes are unique over the original classes, since the kernel of the first map is finite. They still satisfy symmetry. Indeed the central weight lifts as the product of lifts of two paired cocharacters after arranging that downstairs the two cocharacters multiply to the weight. Upstairs the commutator is a morphism from a connected product into a finite kernel and is trivial. Uniqueness makes the lifted weight central. The torus case now applies over a field containing a CM field. These arguments recover \cite[Theorem 1.5, second assertion of Corollary 1.6 and Corollaries 3.16, 3.18]{G}. No assertion about fixed-field geometric lifting for arbitrary totally imaginary fields is needed.

\lab{Returning to Hypothesis 3.2.4}
Under \cite[Hypothesis 3.2.4]{P}, pass temporarily to the field with connected reductive monodromy $J$ in that hypothesis. The multiset condition for all irreducibles gives conjugate symmetry there. To see this, the weights on $J^{\rm ab}$ have a common pair sum as a cocharacter, by applying the condition to characters. Twice the mean in each irreducible is therefore the value of its central character on the corresponding rational central cocharacter $w$ (compute via its determinant). Clear denominators by $d$. The cocharacters $d\mu_{\bar\tau}$ and $dw-d\mu_\tau$ are conjugate in $J$ because characters separate semisimple classes, applied at a generic point of $\Gm$. In a maximal torus divide the Weyl equality by $d$. This also proves integrality of $w$. For any two conjugations the pair sums give the same residue in $B$, since one may use the common central $w$ in $J$ and then map to $H$. Restriction of a labelled class to a field extension just repeats it. Thus the residue identities descend to the original field. Here centrality of $w$ in the ambient $H$ is unnecessary. Constancy of the residue when $R_K$ is real is the missing condition in this setting too.

\lab{Kuga--Satake}
The appeal to Corollary 4.1.27 in the generic case of \cite[Theorem 4.2.13, p.~122]{P} has a direct replacement. For an oriented orthogonal representation with fixed K3 indices $1,-1,0,\ldots,0$, take the Clifford norm for $\nu$ on $\mathrm{GSpin}$. It squares on the central scalars. The lift of a rotation on one hyperbolic plane has norm index one and spin indices zero and one, by the exterior algebra model (the plane generator acts by the occupied-line projector). The opposite rotation is conjugate in rank at least three. Thus $b=1$ everywhere works over any field. Any two lifts with these indices differ by a geometric character of weight zero everywhere, hence by a finite character. This gives exactly the normalization used there. In \cite[Corollary 4.2.20]{P} the comparison with Proposition 4.1.30 concerns checking an already constructed morphism on the geometric subgroup and a Galois section. It uses no universal lifting conclusion.

\newpage
\section{Tensor products in two applications}\label{applications}
The following checks concern the steps invoking \cite[Theorem 3.2.10]{P}. The remaining automorphy arguments are external to this paper.

\lab{An elementary test}
For a geometric representation into the image of the tensor map $\prod_i\GL_{n_i}\to\GL_{\prod_i n_i}$, each projective factor is geometric. At a label choose integer weights for a lift of its projective cocharacter. Their sum modulo $n_i$ is the determinant residue. If each projective factor lifts geometrically, the tensor product of the lifts and the given representation differ by a geometric character. Indeed this character occurs on the intertwining line given by the chosen tensor identification in the appropriate Hom space. Absorb it into one factor. The argument preserves crystallinity at all specified places above $\ell$ by Theorem~\ref{uniform} for a single prime, correcting inertia there by finite global characters. For this single-prime assertion compare at each specified place with a crystalline lift having the same indices. The ratio has finite inertia. Extend its inverse on units trivially on a uniformizer and apply \cite[Proposition A.3]{C} coordinatewise. The possible doubling of the order in the special case is harmless. Over a CM field a projective factor carried to its dual by complex conjugation has opposite determinant residues at paired labels. It therefore admits such a lift. Polarization of the whole tensor may permute the factors, so one must check the individual condition.

\lab{Calegari--Emerton--Gee}
In \cite[Theorem 3.4.3]{CEG} use their Theorem 3.2.17 and first take the two continuous factors up to twist. Apply their conjugate-duality and uniqueness argument on p.~41 \emph{before} asserting de Rhamness. Interchange would give $s_\lambda\simeq\theta\otimes(a_\ell\otimes(a_\ell^c)^\vee)$. Their Lemma 3.4.2 rules this out at the inert place $x$, using their Proposition 1.5.14 to transfer the given inertia type. That lemma uses only the local tensor decomposition. More explicitly, inertia on the tensor has characters $1,\psi$ with $\psi$ of order greater than two. Each factor after a character twist is a sum of characters as in their Lemma 3.2.4. Two nonsingleton character sets cannot multiply to just these two values, since any nontrivial translation preserving a two-element set forces the ratio to have order two. If one factor is scalar on inertia, its conjugate dual is scalar too, again impossible. Thus each projective factor is conjugate-dual and the test applies. This reorders the input to the proof without presuming a geometric lifting theorem over general imaginary fields.

\lab{Feng--Whitmore}
In \cite[Proposition 4.1]{FW} the field $E$ need only contain an imaginary CM field. For that abstract formulation the exact additional check is that each factor's residues descend to $E_{\rm cm}$ and have constant pair sum. We give a way to avoid assuming this check in their Proposition 4.5. The extra Frobenius and regularity hypotheses used there are important. We use the notation of their Sections 3--4.

\newpage
\lab{Projective descent before lifting}
Over $F_{1,\pi}$ begin with the projective factors from the simple ideals of the connected derived group, or with the first, continuous part of \cite[Proposition 4.1]{FW}. These factors are geometric because the projective projections are algebraic on the tensor image. They are unramified at the auxiliary $v$ of their Section 4. Normalize the eigenvalues of each factor at this place by dividing by one of them. Every normalized eigenvalue is a ratio of two eigenvalues of the full tensor. Enlarge the CM coefficient field before choosing the set of primes as allowed just before their Lemma 4.4. One can include all the roots of this single Frobenius polynomial: they are Weil numbers of a common weight, so every conjugation acts on them by $\alpha\mapsto q_v^w/\alpha$, and their normal closure is totally real or CM. This enlargement still gives a positive-density Chebotarev set. The same argument works with the reciprocal polynomial.

Coefficient conjugation $\widetilde c$ therefore inverts every normalized ratio. By purity of the full representation and uniqueness of the simple tensor factors, it permutes the projective factors up to duality as in their (4.2). A transposition between distinct indices, or indeed any moved index, gives equal spectra up to scalar at $v$ for those two factors. Exchanging two different entries gives a repeated eigenvalue of the full tensor, contrary to the choice of $v$. Thus $\widetilde c$ takes each projective factor to its own dual. This avoids using purity of determinants of lifts at this stage.

For each ground conjugation $\sigma$ used in their (4.4), choose a label $\tau$ with $\widetilde c^{-1}\tau=\tau\sigma^{-1}$ as on p.~19 of \cite{FW}. The chosen primes are unramified with Frobenius a conjugation, so the two actions induce the same involution on the quadratic completion. By functoriality of labelled cocharacters the factor and its $\sigma$-conjugate dual have the same projective weights at $\tau$. They must be the same projective factor up to isomorphism: the full polarization permutes the factors up to duality, and two different factors sharing a positive weight difference give a repeated weight of the tensor. Each factor has such a difference by regularity and dimension greater than one. Thus (4.4) holds projectively. Products of these conjugations generate $\Gal(F_{1,\pi}/F)$ as in \cite{FW}. Hence the action over $F$ preserves each matrix factor algebra inside the endomorphisms of the tensor space. Indeed the factors correspond to the simple ideals, and distinct factors cannot be projectively isomorphic since their differentials have distinct kernels. By Skolem--Noether the common normalizer preserving each factor is the tensor image: implement the automorphisms separately and use the scalar commutant. Over $F$ polarization still gives duality on the simple ideals. Its permutation is trivial by restriction to $F_{1,\pi}$, so each projective factor is conjugate-dual. The preceding test now gives the crystalline tensor decomposition. Its restriction also supplies the needed decomposition over $F_{1,\pi}$.

In \cite[Proposition 5.15]{FW} the projective representation is conjugate-dual over the CM field of their Theorem 4.8. Indeed the induced automorphism on $\mathfrak{sl}_{2k+1}$ must be outer since the displayed highest-weight module is not self-dual, and the outer class is inverse transpose. Apply the single-factor test. These verifications do not assert that polarization alone proves the unrestricted abstract Proposition 4.1.
\newpage
\section{A different obstruction in rank five}\label{gu}
In \cite[\S7.1]{Gu}, write $V_\ell$ for the transcendental part of $H^2$ of a K3 surface, $T_\ell=V_\ell(1)$ and $\eta=\det T_\ell$. The quadratic normalization is equivalently the finite part of $\det V_\ell$. We interpret the indicated degree-two map as
\[
   q:\mathrm{GSp}_4\longrightarrow\mathrm{GSO}_5,\qquad
             q(g)=\bigwedge\nolimits^2_0 g ,
\]
the exterior square modulo its similitude line. Its kernel is $\{\pm1\}$. The target is the identity component of the orthogonal similitude group. The projection to $\SO_5$ is $q/\nu$ for the symplectic multiplier $\nu$. These distinctions matter in applying \cite[\S3.2]{P}.

\begin{thm}\label{countergu}
There is a K3 surface over $\Q$ of geometric Picard rank $17$ with full connected normalized monodromy $\SO_5$ for which $V_\ell\otimes\eta$ does not lift through $q$, even on a real decomposition group. This contradicts the exact composite in \cite[Theorem 7.1(1)]{Gu}. The obstruction persists over every field with a real place. A quadratic twist of the target has geometric lifts over $\Q$.
\end{thm}

\lab{The curve}
The descent calculation below is related to the classical distinction between field of moduli and field of definition for a genus-two curve \cite{CQ}. We need the actual square of the descent map on cohomology, which we compute directly.
Over $D=\Q(i)$ take the genus-two curve $C$ in weighted coordinates of weights $1,1,3$ given by $Z^2=f(X,Y)$, where
\[
 f=X^6+X^5Y+X^4Y^2+iX^3Y^3+X^2Y^4-XY^5+Y^6 .
\]
At three degree-one primes of $D$ the polynomial $f(x,1)$ has the following squarefree factor degrees.
\[
\begin{array}{c|r|l}
p&i\bmod\mathfrak p&\text{degrees}\\ \hline
5&2&6\\13&5&1,2,3\\73&27&1,5
\end{array}
\]
For a short verification, the degrees of the gcd with $x^{p^j}-x$, $1\le j\le 6$, are respectively
$(0,0,0,0,0,6)$, $(1,3,4,3,1,6)$ and $(1,1,1,1,6,1)$.
Thus the sextic is separable. The Galois group is transitive, doubly transitive by the five-cycle, and contains a transposition by cubing a permutation of type $(1,2,3)$. It is $S_6$. By Zarhin \cite{Z}, $J=\operatorname{Jac}(C)$ has geometric endomorphism ring $\Z$. Thus $\operatorname{NS}(J_{\bar\Q})$ has rank one by the Rosati description \cite[Proposition 17.2]{AV}. The connected monodromy on $H^1(J)$ is $\mathrm{GSp}_4$ by the dimension-two case of Serre's theorem \cite[Theorem 1.4]{BL}.

\newpage
\lab{Descent and the real involution}
The map $j:{}^c C\to C$, $(X,Y,Z)\mapsto(-Y,X,Z)$ for conjugation $c$ on $D$, is an isomorphism since $f(-Y,X)=\bar f(X,Y)$. Its composite with its conjugate sends $(X,Y,Z)$ to $(-X,-Y,Z)=(X,Y,-Z)$. This hyperelliptic involution induces $[-1]$ on $J$ since a point plus its involute belongs to a fixed pencil. Consequently on $J/\{\pm1\}$ the induced map is a descent datum, and so is its lift to the resolution. Projective Galois descent gives a surface $X/\Q$.

Over $D$ this is the Kummer K3 surface of $J$. Compare \cite[Proposition 2.6]{GS} for the Picard and transcendental calculations. Indeed blow up the sixteen two-torsion points geometrically and quotient by the lifted involution. Locally the involution negates a transverse coordinate to an exceptional curve and fixes the curve. The invariant two-form descends without zeros since its pullback to the blowup vanishes simply on each exceptional curve. Invariant $H^1$ vanishes. Rational cohomology of the quotient is the invariant cohomology by finite pushforward and averaging. In degree two this gives all of $H^2(J)$ plus the sixteen exceptional classes. The pullback scales pairings by degree and identifies the rational divisor subspaces by push-pull. Thus the geometric Picard rank is $17$, and the transcendental part identifies equivariantly with primitive $\bigwedge^2 H^1(J)$, including for the descent maps. The normalized monodromy over $D$ is $\SO_5$ by the isogeny above.

On rational Betti $H^1$ the antiholomorphic map induced by $j$ and conjugation gives $A^2=-I$. Hence its eigenvalues are $i,i,-i,-i$. It preserves the principal polarization as a divisor class with Tate twist, and acts on the untwisted polarization line by $-1$. On $\bigwedge^2$ it has two negative and four positive eigenvalues. Removing the polarization line leaves just one negative eigenvalue on $V_\ell(c)$ by comparison. Thus $\eta(c)=1$ and $\eta$ is trivial since it is already trivial over $D$. In particular the full normalized monodromy is connected.

For any involution on four dimensions with $k$ negative eigenvalues there are $k(4-k)$ negatives on its exterior square. For $k=1,3$ a symplectic similitude involution is impossible. Multiplier $+1$ requires even eigenspace dimensions, and multiplier $-1$ requires equal dimensions. For $k=0,4$ the exterior square is trivial. For $k=2$ removing one line leaves three or four negatives. None gives one. This proves nonexistence, including after restriction to any real place. Equivalently the two preimages of the prescribed involution are $\pm A$ and both square to $-I$.

\newpage
\lab{Repair for this example}
On $H^1(J)$ use transport by $j$ for elements outside $\Gamma_D$, and ordinary transport on $\Gamma_D$. The resulting operators $A_g$ multiply up to $(-1)^{e(g)e(h)}$ for $e:\Gamma_\Q\to\{0,1\}$ the quotient by $\Gamma_D$, by the computed descent defect. Using functorial cohomology transport (inverse pullback for isomorphisms) gives $q(A_g)=V_\ell(g)$ and multiplier $\Q_\ell(-1)(g)$. Then $i^{e(g)}A_g$ is a representation. It is geometric by finite restriction, and its primitive square is $V_\ell\otimes\chi_D$, where $\chi_D=(-1)^e$. This proves Theorem~\ref{countergu}. It occurs in the cohomology of the Weil restriction of $J$ by induction and Frobenius reciprocity. Its multiplier at conjugation is $+1$, which cannot be changed by squaring a character there.

\lab{A general test}
For rank five apply Section~16 to $T_\ell\otimes\eta$. For any resulting spin lift $r$ of indices $0,0,1,1$, the character $\delta=\nu(r)/\Q_\ell(-1)$ is finite by its zero indices. Thus
\[
        q(r)=(V_\ell\otimes\eta)\otimes\delta .
\]
Exact lifting is equivalent to the existence of a finite character $\alpha$ with $\alpha^2=\delta^{-1}$. Indeed all lifts of the normalized representation differ by a scalar character, and a character whose square is finite is finite. For an isomorphism of representations one can first identify their orthogonal models. In the full monodromy case the invariant pairing up to scalar is unique, and projective orthogonal changes of basis lift to $\mathrm{GSp}_4$. In the example $\delta=\chi_D$ has no such root. The argument for Theorem 7.1 in \cite{Gu} uses an exact exterior square to limit coefficient conjugates to quadratic twists. A finite multiplier in that square does not give this inference. Lemma 7.3 and Corollary 7.7 there use Theorem 7.1. The latter application to Theorem 6.11 needs further justification.

For the monodromy issue in Lemma 7.3 there is a separate argument. The transcendental rational Hodge structure is simple by the Lefschetz $(1,1)$ theorem and polarizability. Its endomorphism field has degree dividing five. It is totally real by Zarhin's Hodge group theorem \cite{HZ}, and degree five is impossible since the real plane of types $(2,0),(0,2)$ lies in one eigenspace. Hence the field is $\Q$. The same theorem and the K3 Mumford--Tate theorem \cite{MT} give connected component $\SO_5$ at every prime. This establishes the monodromy conclusion independently of the exact lift.

\newpage
\section{Rank four and two product examples}
There is a separate problem with \cite[Lemma 7.8]{Gu}. Take the Kummer surface of $A\times B$ for the two curves of Section~3. The curves have distinct CM fields and are geometrically nonisogenous. The geometric N\'eron--Severi rank of the product is two by the description via symmetric endomorphisms \cite[Proposition 17.2]{AV}. As in Section~\ref{gu}, the Kummer surface has geometric Picard rank $18$ and its untwisted transcendental part is
\[
                            H^1(A)\otimes H^1(B).
\]
It becomes a sum of characters over $\Q(i,\sqrt3)$. The semisimple part of its monodromy Lie algebra is zero. The proof in \cite{Gu} encounters the potentially abelian possibility without excluding it.

Even excluding potentially abelian inputs would not suffice. Replace $B$ by $B':y^2=x^3+x+1$. Its $j$-invariant $6912/31$ is nonintegral, so it has no CM. The same Picard rank calculation applies. Its connected derived monodromy is $\mathrm{SL}_2$ by the open image theorem for non-CM elliptic curves \cite{Se}. The first projection of the connected joint group is abelian and the second projects onto $\GL_2$. Hence its derived group is $1\times\mathrm{SL}_2$, acting faithfully on the tensor. Its Lie algebra has dimension three instead of six. In both examples the displayed tensor decomposition already exists over $\Q$. Thus neither example disproves potential automorphy, and neither satisfies the additional Lie algebra hypothesis of \cite[Theorem 7.9]{Gu}.

\lab{The lifting step under the actual hypothesis of Theorem 7.9}
Over the field of orientation the tensor map $\GL_2\times\GL_2\to\mathrm{GSO}_4$ is surjective with kernel $(z,z^{-1})$, a torus. The two projective gaps must each be one since the tensor indices are $0,1,1,2$. Take determinant indices one on both sides by Theorem~\ref{uniform}. Absorb the remaining geometric character, of weight zero and thus finite, in either factor. This proves the indicated tensor lifting step, without asserting that all rank-four transcendental representations have this monodromy. Lemma 4.2.22 of \cite{P} is a group calculation. To obtain potential abelian origin use the Kuga--Satake construction \cite[\S4.2]{P} over a finite extension. Its even Clifford module contains both half-spin factors since the split even algebra is a pair of matrix algebras. They have indices $0,1$ and give the same projective maps up to order by the two simple ideals. Each comparison character is then finite. This explains the extra input needed beyond the group calculation. The reduction in \cite[Theorem 7.10]{Gu} still needs separate treatment of the smaller monodromy groups.

\newpage

\section{Related work and verification}
\lab{Mixed parity}
Conrad \cite[Example 6.8]{C} gives a real quadratic example. Patrikis \cite[Proposition 5.5]{S} gives an independence criterion for geometric lifts when the ground field has a real embedding. His potentially CM example \cite[Remark 4.1.32]{P} also suggests the construction in Section~\ref{second}. Once a mixed-parity example is available over a totally real field, its obstruction persists over any extension containing no CM field, since every original embedding extends. The projector in Section 3 realizes this mechanism by algebraic correspondences. The lower bound in Corollary~\ref{minimal} uses only the positive direction of Theorem~\ref{criterion}.

\lab{Other formulations}
The same imaginary-field clause occurs in \cite[Conjecture 1.2]{RI} and \cite[Conjecture 1.1]{RII}. Their discussion of general lifting is motivation for particular constructions. Our example contradicts the general clause. It does not contradict their constructions after extension. In \cite{S} Theorem 5.6 recalls the imaginary case. Proposition 5.5 concerns fields with a real embedding and Lemma 5.3 prescribes exact rational weights. Neither requires the failed congruence assertion. The exact-weight assertion follows by clearing denominators, applying the rank-one criterion and extracting roots modulo finite characters as in Section~\ref{repair}.

\lab{Scope of the comparisons}
The full-monodromy argument in Section~14 is separate from the motivic example. The tensor arguments in Section~17 address the indicated inferences about lifting. The rank-five example in Section~18 distinguishes the torus quotient from a prescribed multiplier, even over $\Q$. These last sections give no counterexample to potential automorphy or to a Hasse--Weil conjecture.

\lab{Finite checks}
The accompanying script \texttt{Patrikis-verification.py} uses only the Python standard library. Run \texttt{python3 -I Patrikis-verification.py} with Python 3.10 or later. It checks the quartic and octic equations, the subgroup calculation, the eight embedding labels, and the tensor projector. It also tests the component action for a nonnormal subfield model, the integral residue calculation, and finite cocycles with trivial and inversion actions. The additional script \texttt{Residue-checks.py} checks the block, residue and tensor arguments on finite models. The script \texttt{Kummer-checks.py} verifies the sextic factor degrees, involution spectra and descent signs of Section~18. The polynomial checks can also be made by hand using the gcd test given there.

\lab{Provenance}
ChatGPT (OpenAI), including GPT-6 for the final audit, generated most of the text and assisted in developing the counterexample and proofs, checking the arguments, searching the literature, and writing the Python verification code. The computations are finite consistency checks. The proofs have not been formally verified or externally refereed.

\newpage
\begingroup\small\raggedright

\endgroup
\end{document}